\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{amscd}
\usepackage[all]{xy}
 
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\usepackage[margin=1.15in]{geometry}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}

\DeclareMathOperator{\Pic}{Pic}

\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\degop}{deg}

\renewcommand{\deg}{\degop}
\newcommand{\isom}{\simeq}
\newcommand{\into}{\hookrightarrow}

\newcommand{\wA}{\widehat{A}}
\newcommand{\wT}{\widehat{T}}
\newcommand{\wt}{\widehat{\tau}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cQ}{\mathcal{Q}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\title{\textbf{A Counterexample to Beauville's\\
Stability Conjecture}\\[4pt]}
\author{Yi Gu \and Lifan Guan}

\begin{document}
\maketitle

\begin{abstract}
We construct a  morphism $f: X\to Y$ from a genus-two
curve to an elliptic curve such that $f_*\mathcal L$ is unstable for every
$\mathcal L\in\Pic^3(X)$. This gives a counterexample to a conjecture of Beauville.
\end{abstract}



%=====================================================================
\section{Introduction}\label{sec:intro}
 
Let $f\colon X\to Y$ be a finite
morphism of smooth projective curves. The stability of vector bundles under
pullback and direct image has been studied extensively; see
\cite{BiswasDasParameswaran,BiswasParameswaran,Gieseker,JRXU,Langer,SunDirect,SunSurvey,Weissmann}.
In particular, direct images need not preserve semistability. In
\cite{Beauville}, Beauville proposed a conjecture concerning the
stability of $f_*\mathcal E$ for a \textit{general} vector bundle $\mathcal E$ on $X$ and reduced it to
the line-bundle case. Namely:

\begin{conjecture}[Beauville \cite{Beauville}]\label{conj:beauville}
Let $f\colon X\to Y$ be a finite morphism of smooth projective connected
complex curves. For every $d\in\mathbb Z$ and a general line bundle
$\mathcal L\in\Pic^d(X)$, the direct image $f_*\mathcal L$ is stable if $g(Y)\geq2$ and
semistable if $g(Y)=1$.
\end{conjecture}

Since being stable/semistable is an open condition, it suffices to prove there exists one such $\mathcal{L}\in \Pic^d(X)$. Beauville proved stability/semi-stability in a range controlled by the
Euler characteristic, together with several further cases
\cite[\S~3--4]{Beauville}. The conjecture has
recently been established when the cover itself is general: Coskun, Larson,
and Vogt proved it for $f$ that is \textit{general} in any component of the
relevant Hurwitz space \cite{CLV}. On the other side, we will give a concrete counterexample to
Conjecture~\ref{conj:beauville} in this paper.

\begin{theorem}\label{thm:main}
There exist a smooth projective curve $X$ of genus $2$, an elliptic curve $Y$,
and a ramified finite morphism $f\colon X\to Y$ of degree $7$ such that
$f_*\mathcal L$ is unstable for every $\mathcal L\in\Pic^3(X)$.
\end{theorem} 

This counterexample is a $(2,7)$-elliptic curve of genus $2$, in the sense studied by Franciosi, Pardini, and Rollenske
\cite{FPR}. The construction is essentially motivated by the Frey--Kani construction of
genus-two curves from isogenies and anti-symplectic torsion gluings
\cite{FreyKani}. The curve $X$ is equipped with another morphism $b\colon X\to B$ to an elliptic curve $B$ of degree $2$. These curves are fitted into the following commutative diagram of fibre products, where the vertical maps $v$, $p$, and $q$ are   \'{e}tale covers of degree $3$.
$$\xymatrix{
B'  \ar[d]_q && X'\ar[ll]_{b'} \ar[rr]^{f'}\ar[d]^v && Y'\ar[d]^p \\ 
B            && X \ar[ll]_b \ar[rr]^f && Y}
$$
We will show in \S~\ref{subsec:commoncover} that for every $\mathcal L\in\Pic^3(X)$, there are
$\mathcal N\in\Pic^1(Y')$ and $\mathcal M\in\Pic^1(B')$ such that
\[
v^*\mathcal L=f'^*\mathcal N\otimes b'^*\mathcal M.
\]
Then we will prove in \S~\ref{sec:proof} that $\mathcal A_{\mathcal L}:=p_*\mathcal N$ admits a nonzero morphism to $f_*\mathcal L$.
By \cite{Atiyah, Beauville}, $\mathcal A_{\mathcal L}=p_*\mathcal N$ is stable. A simple calculation gives:
\[
\mu(\mathcal A_{\mathcal L})=\frac13>\frac27=\mu(f_*\mathcal L). 
\]
Therefore, the saturated image of $\mathcal A_{\mathcal L}$ destabilizes $f_*\mathcal L$.

Although the example above disproves Conjecture~\ref{conj:beauville}, we also
prove a complementary positive result for Galois covers. The precise
statement is the following.

\begin{theorem}\label{thm:galois-generic}
Let $h\colon X\to Y$ be a finite ramified \emph{Galois} morphism between
smooth projective connected complex curves. Assume that $g(Y)\geq 1$, then there is a nonempty Zariski
open dense subset $U_d\subseteq\Pic^d(X)$ for every integer $d$ such that $h_*\mathcal L$ is semistable for
 $\mathcal L\in U_d$.
\end{theorem}

If $h$ is unramified, then the semistability is already obtained by \cite[\S~4]{Beauville}. 

This paper is organized as follows: \S~\ref{Sec: Preliminaries} provides necessary preliminaries, \S~\ref{sec:counterexample} gives the degree-$7$ counterexample and \S~\ref{sec:galois} proves the Galois-cover theorem. Experts can skip \S~\ref{Sec: Preliminaries} at first.

%\textbf{AI disclosure}: 

\section{Preliminaries}\label{Sec: Preliminaries}
We work over $\CC$. All curves are smooth, projective and connected unless
otherwise stated.  

\subsection{Stability of vector bundles on curves}
For a nonzero vector bundle $\mathcal V$ on a smooth projective curve, its \emph{slope} is
$\mu(\mathcal V):=\deg(\mathcal V)/\rk(\mathcal V)$. 

\begin{definition}
A vector bundle $\mathcal V$ is \emph{stable} (respectively,
\emph{semistable}) if 
\[
\mu(\mathcal V')>\mu(\mathcal V), \,\,\,\,\,\,\,\,\,(\text{respectively,} \,\,\,\,\,\,\,\,\,\mu(\mathcal V')\geq\mu(\mathcal V))
\]
for every proper nonzero quotient bundle $\mathcal V\twoheadrightarrow \mathcal V'$. We say $\mathcal V$ is \emph{unstable}, if it is not semistable.
\end{definition}

The following results on stability are well known.
\begin{proposition}\label{Prop: stable}
(1) Let $f: C\to D$ be a separable morphism of curves, $\mathcal E$ be a vector bundle on $D$, then $\mathcal{E}$ is semistable if and only if $f^*\mathcal{E}$ is so. In particular, $\mathcal E$ is unstable if $f^*\mathcal{E}$ is unstable.

(2) (see \cite[\S~4]{Beauville}) Let $f: C\to D$ be an \'etale morphism of curves, then for any semistable vector bundle $\mathcal E$, $f_*\mathcal{E}$ is semistable.
\end{proposition}
\subsection{On Abelian varieties}
 
Let $A$ be an Abelian variety, $\widehat{A}$ be the dual Abelian variety. Denote by $e_n: A[n]\times \wA[n]\to \mu_n$ the Weil pair. 

\subsubsection{On theta group of Abelian varieties}
We recall the theory of theta group on Abelian varieties. The standard reference is \cite[Chapter~IV]{Mumford}.
Given an ample line bundle $\mathcal M$  on $A$, translation defines the polarization
\[
\lambda_{\mathcal M}\colon A\longrightarrow\widehat A=\Pic^0(A),
\qquad a\longmapsto t_a^*\mathcal M\otimes\mathcal M^{-1},
\]
and we write $K(\mathcal M)=\ker\lambda_{\mathcal M}$ the translation stabilizer.
The theta group $\mathcal{G}(\mathcal{M})$ of $\mathcal M$ is the central extension
\[
1\longrightarrow\CC^*\longrightarrow\mathcal G(\mathcal M)
\longrightarrow K(\mathcal M)\longrightarrow 1,
\]
classifying the pair $(a,\tau)$, where $a\in K(\mathcal M)$ and $\tau: T_a^* \mathcal M \simeq \mathcal{M}$ is an isomorphism. Its commutators define the nondegenerated bilinear alternating pairing, known as the \textit{theta pairing}
\[
e^{\mathcal M}\colon K(\mathcal M)\times K(\mathcal M)\longrightarrow\CC^*,\,\,\,\,\,\,\,\, (a,b)\mapsto \overline{\mathstrut a}\cdot\overline{\mathstrut b}\cdot \overline{\mathstrut a}^{-1}\cdot \overline{\mathstrut b}^{-1},
\]
for any lifting $\overline{\mathstrut a},\overline{\mathstrut b}\in \mathcal{G}(\mathcal{M})$ of $a,b\in K(\mathcal{M})$. A finite subgroup $H\subseteq K(\mathcal M)$ is \emph{isotropic} if
$e^{\mathcal M}|_{H\times H}=1$. 

\begin{theorem}[Chapter~IV, \S23 \cite{Mumford}]\label{Thm: descend}
(1) If $H\subseteq K(\mathcal M)$ is isotropic, then the line bundle $\mathcal M$ descends to the quotient $\pi\colon A\to A/H$. If $H$ is furthermore maximal isotropic, the descended polarization is principal.

(2) We have  $$e_n(a,\lambda_{\mathcal{M}}(b))=e^{\mathcal{M}^{\otimes n}}(a,b),$$ for any $a\in A[n], b\in [n]^{-1}(K(\mathcal{M}))$.
\end{theorem}
\begin{remark}\label{rem: numerical equiv}
It is well known that the $\lambda_\cM, K(\mathcal{M}), \mathcal{G}(\mathcal{M})$ and $e^{\mathcal{M}}$ all depend only on the numerical class of $\mathcal{M}$. In particular, in the elliptic curve case, all these depend only on  $\deg\mathcal{M}$.  
\end{remark}

\subsection{On elliptic curves}
Given an elliptic curve $(E,o)$,  denote by $\lambda_E$ the canonical principal polarization associated to the line bundle $\cM=\cO_E(o)$: 
\[
\lambda_E=\lambda_{\cM}: E\simeq \widehat{E}, \,\,\,\,\, x\mapsto t_x^*\cM\otimes \cM^{-1}=\cO_E(x-o).
\] 
We denote by $e_{n,E}$ the theta pairing on $E[n]$ giving by any line bundle of degree $n$ (see Remark~\ref{rem: numerical equiv}). Following from Theorem~\ref{Thm: descend}(2),  $$e_{n,E}(a,b)=e_n(a,\lambda_E(b)), \,\,\,\,\,\,\, \forall a,b\in E[n].$$
By abuse of language, we also call this $e_n$ the Weil pairing.

\subsection{On the decomposition of cyclic cover of Elliptic curves}
 Let  $\pi_n=[n]: A \longrightarrow A$ be the multiplication-by-$n$ map. Then $\pi_n$ is a Galois cover with Galois group $A[n]$. Following \cite[Example~11.18]{vdGM}, we have the following decomposition:
 $$
 (\pi_n)_*\mathcal{O}_A=\bigoplus\limits_{\chi} \mathcal{L}_\chi,
 $$
 where
\begin{itemize}
\item $\chi$ runs through all multiplicative character of $A[n]$;

\item $\mathcal{L}_\chi$ is the line subbundle of $(\pi_n)_*\mathcal{O}_A$ so that the translation operator $$t_a^*|_{\mathcal{L}_\chi}=\chi(a)\cdot \mathrm{id}, \,\,\,\,\,\,\,\forall  a\in A[n].$$

\item $\cL_\chi\in \wA[n]$ is such that $e_n(a,\mathcal{L}_\chi)=\chi(a), \,\,\, \forall  a\in E[n]$.
\end{itemize}

Let $u: F\to E$ be a finite homomorphism of elliptic curves of degree $n$. Then the multiplication-by-$n$ map of $E$ factors through $u$ as:
$$\pi_n: E \stackrel{v}{\longrightarrow} F \stackrel{u}{\longrightarrow} E.$$ And thus $v$ is a Galois cover with Galois group $G:=\mathrm{Ker}(v)$ and $u$ with Galois group $\mathrm{Ker}(u)=E[n]/G$. The above decomposition of $(\pi_n)_*\cO_E$ then gives:
$$u_*\mathcal{O}_F=\bigoplus\limits_{\chi,\chi(G)=1}\mathcal{L}_\chi=\left(\bigoplus\limits_{\chi}\mathcal{L}_\chi\right)^G\subseteq \bigoplus\limits_{\chi}\mathcal{L}_\chi=(\pi_n)_*\mathcal{O}_E.$$

It is classical that $v$ is dual to $u$ in the sense of  canonical principal polarizations: $$v=\lambda_F^{-1}\cdot \widehat{u} \cdot \lambda_E.$$ In other words, given $a\in E[n]$, $\cM:=\lambda_E(a)=\cO_E(a-o_E)$, then 
\[u^*\cM= \cO_F(v(a)-o_F)=\lambda_F(v(a)).\]
In summary, we have
\begin{proposition}\label{prop: decomposition}
Given any $\cM\in \widehat{E}[n]$, and $b\in \mathrm{Ker}(u)$ then $u^*\cM= \lambda_F(b)$ if and only if $$\chi(b)=e_{n,\widehat{E}}(\cL_\chi,\cM)$$ for all $\chi$ with $\chi|_G\equiv 1$. 
\end{proposition} 
 \begin{proof}
 We can write $\cM=\cO_E(a-o_E)= \lambda_E(a)$ for some $a\in E[n]$, then $u^*\cM= \lambda_F(b)$ if and only if $b=v(a)$. That is equivalent to 
 \[\chi(b)= \chi(a)=e_n(\cL_\chi,a)=e_{n,\widehat{E}}(\cL_\chi, \lambda_E(a))=e_{n,\widehat{E}}(\cL_\chi,\cM),\] for all $\chi$ with $\chi_G\equiv 1$.
 \end{proof}

\section{The counterexample to Conjecture~\ref{conj:beauville}}\label{sec:counterexample}

%=====================================================================
\subsection{A genus-two Jacobian with two elliptic directions}\label{sec:genus2}
%=====================================================================

We now construct the geometric input to Theorem~\ref{thm:main}. The
construction is a specialization of the Frey--Kani construction as organized in
\cite[Example~3.9]{FPR}. We include the intersection and torsion calculations
because they are essential for the counterexample.

Choose an elliptic curve $F$ with $\End(F) = \Z$, and choose a cyclic subgroup
$\Gamma_5 \subset F$ of order $5$. Put
\[
E:= F, \qquad E':= F/\Gamma_5,
\]
and consider
\[
\varphi = [3] \colon F \longrightarrow E, \qquad
\varphi' \colon F \longrightarrow E' = F/\Gamma_5.
\]
Thus
\[
\deg \varphi = 9, \qquad \deg \varphi' = 5, \qquad
\ker \varphi \cap \ker \varphi' = F[3] \cap \Gamma_5 = \{0\}.
\]
The homomorphism
\[
i = (\varphi, \varphi') \colon F \into E \times E'
\]
is therefore an embedding.

Set
\[
D_1: = E \times \{0\}, \qquad D_2: = \{0\} \times E', \qquad
H: = i(F[2]) \subset (E \times E')[2].
\]
and $\cL_{2,2}:=\cO(2D_1+2D_2)$ on $E\times E'$.

\begin{lemma}\label{lem: H is isotropic}
We have $K(\cL_{2,2})=(E\times E')[2]$ and the subgroup $H$ is maximal isotropic for the theta pairing $e^{\cL_{2,2}}$.
\end{lemma}
\begin{proof}
The line bundle $\cL_{2,2}$ is of type $(2,2)$ on $E\times E'$, so $K(\cL_{2,2})=(E\times E')[2]$ and 
$$
e^{\cL_{2,2}}(i(a),i(b))=e_{2,E}(\varphi(a),\varphi(b))\cdot e_{2,E'}(\varphi'(a),\varphi'(b)).
$$ for any $a,b \in F[2]$. On the other hand, following the functoriality of theta pairing, we have
$$ 
e_{2,E}(\varphi(a),\varphi(b))=e_{2\cdot \deg\varphi, F}(a,b)=e_{2,F}(a,b)^{\deg \varphi}=e_{2,F}(a,b)^9=e_{2,F}(a,b),  
$$$$
e_{2,E'}(\varphi'(a),\varphi'(b))=e_{2\cdot \deg\varphi', F}(a,b)=e_{2,F}(a,b)^{\deg \varphi'}=e_{2,F}(a,b)^5=e_{2,F}(a,b).
$$
Thus $e^{\cL_{2,2}}(i(a),i(b))=e_{2,F}(a,b)^2\equiv 1.$ Namely, $H$ is isotropic. It is maximal since   $H$ has half $\Z/2\Z$ dimension of $K(\cL_{2,2})$.
\end{proof} 

Denote by 
\[
\pi: E\times E' \to A:=E\times E'/H
\] the quotient Abelian variety by $H$.
Following Theorem~\ref{Thm: descend} and Lemma~\ref{lem: H is isotropic}, $\cL_{2,2}$ descends to a principal polarization $\Theta$ on $A$.  This is the degree-$2$ Frey--Kani construction \cite[Proposition~2.3]{FPR}.

\begin{lemma}\label{lem:indec}
The principal polarization $\Theta$ is indecomposable. This theta divisor is a
smooth curve $X$ of genus $2$, and $(A, \Theta) \isom (J(X), \Theta_X)$.
\end{lemma}

\begin{proof}
The standard classification of  principally
polarized abelian surfaces gives two possibilities:
either the wanted case: (1) $\Theta$ is indecomposable, and $(A,\Theta)\simeq(J(X),\Theta_X)$ for a smooth genus-two curve $X$;
or the case to be excluded: (2) $\Theta=C_1+C_2$ were reducible, the $C_i$ would be elliptic curves with
$C_1\cdot C_2=1$.

Let $Z_i=\pi(D_i), i=1,2$. By construction, the map $\pi: D_i\to Z_i$ is an isomorphism, hence $\pi^*Z_i\equiv 4D_i$ as $\deg\pi=4$. So 
\[
Z_1\cdot Z_2=\frac{\pi^*Z_1 \cdot \pi^* Z_2}{4}=4D_1\cdot D_2=4,
\]
and
\[2\Theta\equiv Z_1+Z_2, \,\,\,\,\,\text{since} \,\,\,\,\, 2\pi^*\Theta=4(D_1+2D_2)\equiv \pi^*(Z_1+Z_2).
\]
If $\Theta=C_1+C_2$ were reducible, intersecting with $2\Theta\equiv Z_1+Z_2$ so that $(C_1+C_2)\cdot (Z_1+Z_2)=4$ forces  either $C_1\cdot Z_1=C_1\cdot Z_2=1$ or $C_1\cdot Z_1=0, C_1\cdot Z_2=2$. 
In the first case,  quotient by $C_1$ gives isomorphisms $A/C_1\simeq Z_i$ for both $i=1,2$. A contradiction to the fact  $Z_1\simeq E$ and $Z_2\simeq E'$ are not isomorphic, see the Lemma~\ref{lemma: non-isomorphic} in the following. In the latter case, we  have $C_1\equiv Z_1$. A contradiction to that $Z_1\cdot Z_2=4, C_1\cdot Z_2=2$. We are done.
\end{proof}
\begin{lemma}\label{lemma: non-isomorphic}
The elliptic curves $E$ and $E'$ are not isomorphic.
\end{lemma}
\begin{proof}
Otherwise, an isomorphism \(E\simeq E'\) would produce an endomorphism of \(F\) of degree \(5\), impossible because \(\End(F)=\mathbb Z\).
\end{proof}
From now on, we identify $X=\Theta$ and $J(X)=A$.

\subsection{Elliptic directions of degrees \texorpdfstring{$2$}{2} and
\texorpdfstring{$7$}{7}}\label{subsec:directions}

Next we construct the two morphisms from $X$ to two elliptic curves. Given an elliptic curve $T$, and a non-zero homomorphism $\tau: T \to J(X)$, it dual homomorphism $\wt: J(X)\to \wT$ induces a finite map $j: X\hookrightarrow J(X) \stackrel{\wt}{\longrightarrow} \wT$ onto an elliptic curve.

\begin{proposition}\label{prop: degree of dual map}
We have identity $\deg j=\deg \tau^*\Theta$.
\end{proposition}
 \begin{proof}
 The map $\wt$ can be identified with $\mathrm{Alb}(j)$ while $\tau$ is identified with $j^*: T=\Pic^0(\wT) \to J(X)=\Pic^0(X)$. In particular, it is classical that $\wt\cdot \lambda_\Theta \cdot \tau=[\deg j]\cdot \lambda_T$, see \cite[{\S}3, proof of Theorem~3.7, pp.~161--162]{BeauvillePrym}. On the other hand, following  from the functoriality of the $\lambda$ map, we have $\wt\cdot \lambda_\Theta \cdot \tau=\lambda_{j^*\Theta}$.
 $$
\xymatrix{
T \ar[rr]^\tau \ar[d]_{\lambda_{\tau^*\Theta}=[j]\cdot \lambda_T} && J(X)\ar[d]^{\lambda_{\Theta}} \\
\widehat{T} && \ar[ll]_{\widehat{\tau}} \widehat{J}(X)
}
$$ 
Counting degrees then gives:
\[
(\deg j)^2[\deg j]\cdot \lambda_T=\lambda_{j^*\Theta}=(\deg j^*\Theta)^2.
\]
We are done.
 \end{proof}

Inside $A = J(X)$, we have two elliptic subcurves:
\[
S_2 = \pi(D_2), \qquad S_7 = \pi(i(F)).
\]
The restriction of $\pi$ to $D_2$ is injective, while its restriction to $i(F)$
has kernel $i(F[2])$ and degree $4$. The projection
formula gives
\[
\Theta \cdot S_2 = \pi^*\Theta \cdot D_2 = 2,
\]
and
\[
4(\Theta \cdot S_7) = \pi^*\Theta \cdot i(F)
= 2(D_1 + D_2) \cdot i(F)
= 2(\deg \varphi' + \deg \varphi) = 2(5 + 9) = 28.
\]
Thus
\[
\Theta \cdot S_2 = 2, \qquad \Theta \cdot S_7 = 7.
\]

By the beginning of this subsection, we therefore obtain elliptic curves $B=\widehat{S}_2$, $Y=\widehat{S}_7$ and finite morphisms
\[
b \colon X \longrightarrow B, \quad \deg b = 2, \qquad
f \colon X \longrightarrow Y, \quad \deg f = 7,
\]
chosen so that we have the following commutative diagram:
$$
\xymatrix{
\Pic^0(B)\ar[d]^{\simeq }\ar[rr]^{b^*} && \mathrm{Pic}^0(X)\ar@{=}[d] &&\Pic^0(Y)\ar[d]^{\simeq }\ar[ll]_{f^*}\\
S_2\ar@{^{(}->}[rr] && J(X) && S_7\ar@{_{(}->}[ll] }  
\label{eq:directions}
$$

Moreover, these two elliptic curves $S_2$ and $S_7$ share their $3$-torsion.

\begin{proposition}\label{prop:3torsion}
The two elliptic directions satisfy
\[
S_2 \cap S_7 = \pi(i(F[3])) = S_2[3] = S_7[3].
\]
In particular, there is a unique isomorphism
\[
\alpha \colon  \Pic^0(Y)[3]\stackrel{f^*}{\simeq} S_7[3]=S_2[3]\stackrel{{b^*}^{-1}}{\simeq} \Pic^0(B)[3]  
\]
such that
\begin{equation}\label{eq:alpha}
f^*a = b^*\alpha(a) \qquad \text{for every } a \in \Pic^0(Y)[3].
\end{equation}
This isomorphism is anti-symplectic with respect to the pairing $e_{3,S_7}$ and $e_{3,S_2}$.
\end{proposition}

\begin{proof}
For $x\in F$, $i(x)=(3x,\overline{x})\in E\times E'$. By construction $\pi(i(x))\in S_7$ belongs to $S_2$ if  $\pi(i(x))=\pi(0,\overline{y})$ for some $\overline{y}\in E'$. Namely,  $$(3x,\overline{x}-\overline{y})= i(x')=(3x',\overline{x}')$$ for some $x'\in F[2]$. Namely $x$ is a $3$-torsion after modulo $F[2]$. In other words, $S_2\cap S_7=S_7[3]$. The other equality $S_2\cap S_7=S_2[3]$ follows immediately then. 

Note that the two natural projections $F \to S_i, i=2,7$ has degree $5,4$ coprime to $3$, so the natural map $\pi\cdot i: F[3]\to S_2[3]=S_7[3]$ is an isomorphism. For any $(a,b)\in S_2[3]=S_7[3]$, choose  $a',b' \in F[3]$ so that $a=\pi(a'),b=\pi(i(b'))$. Then the functoriality of theta pairing gives:
\begin{align*}
e_{3,S_7}(a,b)&=e_{12,F}(a',b')=e_{3,F}(a',b')^4=e_{3,F}(a',b'),\\
e_{3,S_2}(a,b)&=e_{15,F}(a',b')=e_{3,F}(a',b')^5=e_{3,F}(a',b')^{-1}.
\end{align*}
Hence the isomorphism $\alpha$ is anti-symplectic.
\end{proof}

\subsection{The common cover}\label{subsec:commoncover}
Fixing any $\eta_Y\in \Pic^0(Y)[3]$, set $\eta_B:=\alpha(\eta_Y)\in \Pic^0(B)[3]$, then $\eta:=f^*\eta_Y=b^*\eta_B$ in $\Pic^0(X)[3]$. In particular, the \'etale cyclic covers $p: Y'\to Y$ and $q: B'\to B$ defined by 
\begin{align*}
\cO_{Y'}=\cO_Y\oplus \eta_Y \oplus \eta_Y^{\otimes 2}\\
\cO_{B'}=\cO_B\oplus \eta_B \oplus \eta_B^{\otimes 2}
\end{align*}
pull back to a common \'etale cover on $X$. Namely, we have the following commutative cartesian diagram 
$$\xymatrix{
B'  \ar[d]_q && X'\ar[ll]_{b'} \ar[rr]^{f'}\ar[d]^v && Y'\ar[d]^p \\ 
B            && X \ar[ll]_b \ar[rr]^f && Y}.
$$
We then fix a generator $\sigma$ (resp. $\sigma_B, \sigma_Y$) of the cyclic Galois group of the  \'etale covers $v$ (resp. $q, p$) such that it acts on $\eta$ (resp. $\eta_B, \eta_Y$) by a fixed primitive cubic root $\mu_3$.
 
Given elliptic curve structures on $Y'$ and $B'$ so that $p,q$ are homomorphisms, then the Galois automorphism $\sigma_Y, \sigma_B$ are realized by translations $\sigma_Y=t^*_{\overline{y}}$ and $\sigma_B=t^*_{\overline{b}}$ for  unique $\overline{y}\in \mathrm{Ker}(p)$ and $\overline{y}\in \mathrm{Ker}(q)$. Thus for any line bundle $\cN_1$ of degree $1$ on $Y'$, we have 
\[
\sigma_Y^*\cN_1\otimes \cN_1^{-1}=t_{\overline{y}}^*\cN_1\otimes \cN_1^{-1}=\cO_{Y'}(\overline{y}-o_{Y'})=\lambda_Y(\overline{y}).
\]

\begin{lemma} \label{lem:deck}
For  $\cP\in \Pic^0(Y)[3]$, $p^*\cP\simeq \sigma^*\cN_1\otimes \cN_1^{-1}$ if and only if $e_{3,\widehat{Y}}(\eta_Y,\cP)=\mu_3$.
\end{lemma}
 \begin{proof}
 By construction, 
 \[t^*_{\overline{y}}|_{\eta_Y}=\mu_3\cdot \mathrm{id}, \quad t^*_{\overline{y}}|_{\eta^{\otimes 2}_Y}=\mu^2_3\cdot \mathrm{id}.\]
 It follows from Proposition~\ref{Sec: Preliminaries}, $p^*\cP\simeq \sigma^*\cN_1\otimes \cN_1^{-1}=\lambda_{Y}(\overline{y})$ if and only if 
 \[
e_{3,\widehat{Y}}(\eta_Y,\cP)=\mu_3,  \quad e_{3,\widehat{Y}}(\eta^{\otimes 2}_Y,\cP)=\mu^2_3.
 \]We are done.
 \end{proof}
 Now fixing one such $\cP$ and take $\cQ=\alpha(\cP)\in \Pic^0(B)[3]$. Then for any $\cM_1$ of degree one on $B'$ we have 
 $$q^*\cQ^{-1}\simeq \sigma_B^*\cM_1\otimes \cM_1^{-1}.$$
In fact, it follows from the fact $\alpha$ is anit-symplectic  that $e_{3,\widehat{B}}(\eta_B,\cQ^{-1})=e_{3,\widehat{Y}}(\eta_Y,\cP)=\mu_3$.
\begin{lemma}
Take $\cR:=f'^*\cN_1\otimes b'^*\cM_1$, with $\cN_1,\cM_1$ line bundles on $Y',B'$ of degree one as above, then $\sigma^*\cR\simeq \cR$.
\end{lemma}
\begin{proof}
We have:
\begin{align*}
\sigma^*\cR\otimes \cR^{-1}&\simeq f'^*(\sigma_Y^*\cN_1\otimes \cN_1^{-1})\otimes b'^*(\sigma_B^*\cM_1\otimes \cM_1^{-1})\\
                             &\simeq f'^*p^*\cP\otimes b'^*q^* \cQ^{-1}\\
                             &\simeq v^*(f^*\cP\otimes b^*\cQ^{-1})\\
                             &\simeq v^*\cO_X\\
                             &\simeq \cO_{X'}.
\end{align*}
\end{proof}
Since $v: X'\to X$ is a cyclic \'etale cover with generator $\sigma$, this $\cR$ can descend to a line bundle $\cL_1$ on $X=X'/<\sigma>$. Computation gives its degree:
$$
\deg \cL_1=\dfrac{\deg(\cR)}{3}=\dfrac{2+7}{3}=3.
$$
\begin{corollary}~\label{cor:factor}
For any line bundle $\cL\in \mathrm{Pic}^3(X)$ of degree $3$, there are  $\cN\in \mathrm{Pic}^1(Y')$ and $\cM\in\mathrm{Pic}^1(B')$ such that $v^*\cL\simeq f'^*\cN\otimes b'^*\cM$.
\end{corollary}
  \begin{proof}
 By the previous lemma, $v^*\cL_1=f'^*\cN_1\otimes b'^*\cM_1$. Note $\cL$ differs from $\cL_1$ by an line bundle in $\Pic^0(X)$ and the homomorphism
\[
\Phi=(f^*,b^*) \colon \Pic^0(Y) \times \Pic^0(B) \longrightarrow \Pic^0(X) 
\]
is an isogeny, in particular surjective. The corollary then follows.
  \end{proof}

%=====================================================================
\subsection{Instability of the direct image}\label{sec:proof}
%=====================================================================
We can now prove the instability
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $\cL\in\Pic^3(X)$ and choose $\cN,\cM$ as in
Corollary~\ref{cor:factor}. A simple calculation gives that $f_*\cL$ has degree $2$ and rank $7$. Set $\mathcal A_{\cL}:=p_*\cN$. It is a semistable bundle (see \cite[\S~4]{Beauville}) of degree $1$ and rank $3$.

Noticing a degree-one line bundle on an elliptic curve has a section, so $H^0(X',b'^*\cM)\ne0$. Recall in finite \'etale case, $p^*$ is also the right adjoint of $p_*$, we have:
\[
\begin{aligned}
\operatorname{Hom}_Y(\mathcal A_\cL,f_*\cL)&=\operatorname{Hom}_Y(p_*\cN,f_*\cL)\\
&\simeq \operatorname{Hom}_{Y'}(\cN,p^*f_*\cL)\\
&\simeq \operatorname{Hom}_{Y'}(\cN,f'_*v^*\cL)\\
&\simeq \operatorname{Hom}_{X'}(f'^*\cN,v^*\cL)\\
&=H^0(X',v^*\cL\otimes f'^*\cN^{-1})\\
&=H^0(X',b'^*\cM)\ne0.
\end{aligned}
\]
But 
\[
\mu(\mathcal A_{\cL})=\frac{1}{3}>\frac{2}{7}=\mu(f_*\cL).
\]
So $f_*\cL$ is not semistable. 
\end{proof}

\begin{remark}\label{rem:basechange}
One can also argue as: $p^*f_*\cL=f'_*(v^*\cL)=\cN\otimes f'_*b'^*\cM$. As $\cM$ is effective, there is an embedding $\cN\to p^*f_*\cL$. As $$\mu(\cN)=1>\mu(p^*f_*\cL)=6/7,$$
$p^*f_*\cL$ is unstable. So is $f_*\cL$, see Proposition~\ref{Prop: stable}.
\end{remark}

%=====================================================================
\section{Generic semistability for Galois covers}\label{sec:galois}

The counterexample above concerns a fixed non-Galois cover. We now prove
Theorem~\ref{thm:galois-generic}, beginning with two auxiliary lemmas. The
argument shows that the instability constructed here depends on the special
cover and on the chosen degree component of its Picard variety.

\begin{definition}
A finite morphism $h\colon X\to Y$ is \emph{genuinely ramified} if it does not
factor as $X\to Y'\to Y$, where $Y'\to Y$ is a connected finite \'{e}tale
morphism of degree greater than one.
\end{definition}

By definition, any $h: X\to Y$ factors as 
\[
X\stackrel{h'}{\longrightarrow} Y'\stackrel{\pi}{\longrightarrow} Y
\] 
where $h'$ is genuinely ramified and $\pi$ is \'etale. In case $h$ is Galois, $h'$ is automatically Galois while $\pi$ may not. 
\begin{lemma}\label{lem:galois-injective}
If $h\colon X\to Y$ is genuinely ramified, then the pullback
\[
h^*\colon \Pic^0(Y)\longrightarrow \Pic^0(X)
\]
is injective.
\end{lemma}
\begin{proof}
If $h^*\cM \simeq\mathcal O_X$, then
$\cM^{\deg h}=Nm_h(h^*\cM)=Nm_h(\cO_X)=\cO_Y$ by the norm identity. If $n:=\mathrm{ord}(\cM)$ in $\Pic^0(Y)$ is greater than one, the cyclic cover
\[
Y'=\operatorname{Spec}_Y\left(\bigoplus_{i=0}^{n-1}\cM^{i}\right)
\longrightarrow Y
\]
is finite \'{e}tale and connected and trivialized over $h:X\to Y$. In particular, $h$ factors through $Y'$, a contradicting genuine ramification. Thus $\alpha=\mathcal O_Y$.
\end{proof}

\begin{lemma}\label{lem:galois-norm}
Let $h\colon X\to Y$ be a finite Galois morphism with group $G$. For every
$\cL\in J(X)$,
\[
h^*\operatorname{Nm}_h(\cL)\simeq
\bigotimes_{\gamma\in G}\gamma^*\cL.
\]
\end{lemma}
\begin{proof}
For a divisor $D$ representing $\cL$, the Galois identity
$h^*h_*D=\sum_{\gamma\in G}\gamma D$ gives
\[
h^*\operatorname{Nm}_h(B)\simeq
\bigotimes_{\gamma\in G}\gamma^*B.
\]
\end{proof}

We  first prove the generic semistability for genuinely ramified covers.
\begin{theorem}\label{thm: genuinely ramified}
Let $h: X\to Y$ be a genuinely ramified Galois cover, then for any $d\in \Z$, there is an open dense subset $U_d\subseteq \Pic^d(X)$ such that $h_*\cL$ is semistable for all $\cL\in U_d$.
\end{theorem}
\begin{proof}
Fix any $d\in \Z$ and set $G=\mathrm{Gal}(X/Y)$ with $g:=|G|=\deg h$. The pushforward  $(f\times \mathrm{id})_*\cP$ of the Poincar\'{e} bundle on $X\times \Pic^d(X)$ to $Y\times \Pic^d(X)$ gives a flat family of vector bundles on $Y$ parametrized by $\Pic^d(X)$ whose fiber at $\cL\in \Pic^d(X)$ is $h_*\cL$.  

Suppose $f_*L$ is unstable for any $\cL$, By the relative Harder--Narasimhan theorem of Shatz \cite{Shatz}, the
Harder--Narasimhan type is constant on a nonempty open subset $U\subseteq \Pic^d(X)$. Take $e$ and $r$ to be the degree and rank of the first Harder--Narasimhan term over $U$.  In particular, the first term of the relative filtration is a subbundle of $(f\times \mathrm{id})_*\cP$ on $Y\times U$. Take $e$ and $r$ to be the degree and rank of the first Harder--Narasimhan term over $U$. Taking determinant over $U$ then define a morphism $\delta: U \to \Pic^e(Y)$. Following the celebrate Weil's trick, the map $\delta$ actually extends to a genuine morphism $\delta: \Pic^d(X)\to \Pic^e(Y)$ because its target is Abelian.  The projection formula gives
\[
\delta(\cL\otimes h^*\cN)=\delta(\cL)\otimes \cN^{\otimes r}
\qquad (\cN\in \Pic^0(Y)).
\]
and the natural identity $h_*(\gamma^*\cL)=h_*\cL$ gives $\delta\circ \gamma^*=\delta$ for any $\gamma\in G$.
Choose $\cL_0\in \Pic^d(Y)$ and define 
\[
\psi: \Pic^0(X)\to \Pic^0(Y), \quad \psi(\cM)=\delta(\cL_0\otimes \cM)\otimes\delta(\cL_0)^{-1}.
\]
Then $\psi\colon \mathrm{Pic}^0(X)\to \Pic^0(Y)$ is a homomorphism satisfying
$\psi\circ h^*=[r]$.
Take $\cN_\gamma:=(\gamma^{-1})^*\cL_0\otimes \cL_0^{-1}\in \mathrm{Pic}^0(X)$, then for any $\cM\in \mathrm{Pic}^0(X)$,
\[
\begin{aligned}
\psi(\gamma^*\cM)&=\delta(\cL_0\otimes \gamma^*\cM)\otimes \delta(\cL)^{-1}\\
&=\delta((\gamma^{-1})^*(\cL_0\otimes \gamma^*\cM))\otimes \delta(\cL)^{-1}\\
&=\delta(\cL_0\otimes \cN\otimes \cM) \otimes \delta(\cL)^{-1}\\
&=\psi(\cN\otimes \cM)\\
&=\psi(\cN)\otimes \psi(\cM).
\end{aligned}
\]
The special case $\cM=\cO_X$ gives $\psi(\cN)=\cO_Y$ and thus $\psi\circ \gamma^*=\psi$. The pullback--norm identity then gives
\[
h^*\circ\operatorname{Nm}_h
=
\sum_{\gamma\in G}\gamma^*
\]
as homomorphisms from $J(X)$ to $J(X)$.
Since $h_*\gamma^*\mathcal L\simeq h_*\mathcal L$ for every
$\gamma\in G$, the determinant of the maximal destabilizing subbundle is
invariant under $\gamma^*$. After identifying $\Pic^d(X)$ with $J(X)$,
this gives
\[
\psi\circ\gamma^*=\psi.
\]
Consequently,
\[
\begin{aligned}
[r]\circ\operatorname{Nm}_h
&=\psi\circ h^*\circ\operatorname{Nm}_h\\
&=\psi\circ\sum_{\gamma\in G}\gamma^*\\
&=\sum_{\gamma\in G}\psi\circ\gamma^*\\
&=[g]\circ\psi.
\end{aligned}
\]
Write $g=g_0\cdot N$, $r=r_0\cdot N$ with $\gcd(g_0,r_0)=1$. Since
$\operatorname{Hom}(\Pic^0(X),\Pic^0(Y))$ is torsion-free, there is an $\varrho \in \operatorname{Hom}(\Pic^0(X),\Pic^0(Y))$ so that  
\[
\operatorname{Nm}_h=[g_0]\circ\varrho, \quad \psi=[r_0]\circ \varrho.
\]
As $r<g$ by the unstable assumption, $g_0>1$. It is classical that $\operatorname{Nm}_h$ can be identified with the induced map $\mathrm{Alb}_h$ on Albanese varieties through the canonical principal polarizations, and $h^*$ is then its dual map, see \cite[{\S}3, proof of Theorem~3.7, pp.~161--162]{BeauvillePrym}. Following $\operatorname{Nm}_h=[g_0]\circ\varrho$, $h^*$ factor through the multiplicative-by-$g_0$ map, too. A contradiction to Lemma~\ref{lem:galois-injective}. We are done.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:galois-generic}]
In general, if $h:X\to Y$ is Galois, then it factor through $h=\pi\circ h'$ with $h'$ genuinely ramified Galois and $\pi$ \'etale. For any $d$, it is proved in Theorem~\ref{thm: genuinely ramified}, $h'_*\cL$ is semistable for $\cL$ belonging to an open dense subset $U_d\in \mathrm{Pic}^d(X)$. It follows from \cite[\S~4]{Beauville}, that $\pi_*$ preserves semistability. Thus, for $\cL\in U_d$, $h_*\cL=\pi_*h'_*\cL$ is semistable. We are done.
\end{proof}

\begin{remark}\label{rem:galois-scope}
The theorem proves generic semistability and makes no assertion of generic
stability. The Galois hypothesis enters through the pullback--norm identity
and invariance under deck transformations. The degree-$7$ map constructed in
this paper is not Galois: by Riemann--Hurwitz its total ramification degree is
$2$, whereas a ramified Galois cover of prime degree $7$ has total
ramification degree divisible by $6$. Thus Theorem~\ref{thm:galois-generic}
does not conflict with Theorem~\ref{thm:main}.
\end{remark}

%=====================================================================

\vspace{2cm}
\noindent
\begin{minipage}[t]{0.48\linewidth}
  \textbf{Yi Gu}\\
  School of Mathematical Sciences,\\
   Soochow University,\\
    Suzhou 215006, P. R. of China.\\
  Email: sudaguyi2017@suda.edu.cn
\end{minipage}%
\hfill
\begin{minipage}[t]{0.48\linewidth}
  \textbf{Lifan Guan}\\
  Institute for Theoretical Sciences, School of Science, \\
  Westlake University, \\
600 Dunyu Road,  Hangzhou 310030, China. \\
  Email: guanlifan@westlake.edu.cn
\end{minipage}

\end{document}